\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\allowdisplaybreaks[2]
\title[Mixed tests with local and joint monitoring]{False discovery control for mixed p-values and e-processes under local and joint monitoring}
\author{Eren Ercan}
\thanks{\textit{Email address:} \texttt{eren321@gmail.com}}
\date{}
\hypersetup{pdftitle={False discovery control for mixed p-values and e-processes under local and joint monitoring},pdfauthor={Eren Ercan}}
\theoremstyle{definition}
\newtheorem*{slateconjecture}{Conjecture}
\newtheorem{slatequestion}{Question}
\begin{document}
\begin{abstract}
A polynomial linear program computes the sharp worst false discovery risk for any menu of mixed p-value and e-value step-up rules with a given null set under arbitrary dependence. It constructs attaining laws, including after selection of the rule. For sequential tests valid only in their own filtrations, replacing each mean constraint by crossing constraints gives the sharp risk of the worst decision across all times and rules. A synchronized construction attains the bound asymptotically even with local nonnegative supermartingales. For e-BH under the global null the sharp local-monitoring inflation is the harmonic number up to saturation.
\end{abstract}
\maketitle

\section{Mixed critical values}

Among $M$ hypotheses let $I$ be the fixed true null set, $|I|=m$.
For each $i$ the interface gives either a p-value $P_i\in[0,1]$
or an e-value $E_i\ge0$. Under a true null, respectively,
\[
 \Prob(P_i\le t)\le t\quad(0\le t\le1),\qquad \E E_i\le1 .
\]
There are no other distributional restrictions. Write $i\in P$ or
$i\in E$ for its type. Rule $a$ in a finite set $\mathcal A$ has
thresholds $b_{iar}$, $1\le r\le M$. For a p-coordinate they are
nondecreasing in $r$ and in $(0,1)$, and for an e-coordinate they are
nonincreasing in $r$ and in $(0,\infty)$. At rank $r$ a coordinate
passes if $P_i\le b_{iar}$ or $E_i\ge b_{iar}$ according to type.
Set $R_a$ equal to the largest rank with at least that many passes,
or zero. Reject all passes there, none at zero. Monotonicity
ensures precisely $R_a$ rejections. Write $V_a$ for the number in $I$.

For each rule prescribe a nonnegative loss $f_a(r,k)$, zero at
$k=0$. Examples include $k/r$ for false discovery rate (FDR) and
$\ind\{k>\gamma r\}$ for false discovery exceedance (FDX).
The risk of interest is
\begin{equation}\label{risk}
 \sup_{\rm laws}\E\max_{a\in\mathcal A} f_a(R_a,V_a).
\end{equation}
The maximum protects any choice based on the evidence. For a single
rule \eqref{risk} is its usual worst-case risk.

Benjamini and Yekutieli \cite{BY} studied p-value FDR under dependence.
Romano and Shaikh \cite{RS} derived step-up critical constants for
generalized error rates. Wang and Ramdas \cite{WR} proved FDR control
for e-BH under arbitrary dependence. Ignatiadis, Wang and Ramdas
\cite{IWR} use e-values to weight p-values on the same hypotheses.
Here evidence types can be disjoint, thresholds need not factor into
a weight and a common curve, and the output includes attaining laws
for a menu of rules.

\section{A linear program for risk}

Use cells $j=(a,r,k)$ with $a\in\mathcal A$, $1\le r\le M$ and
\[
 \max(1,r-M+m)\le k\le\min(r,m).
\]
Write $b_{ij}=b_{iar}$ and $f_j=f_a(r,k)$. Choose nonnegative
numbers $z_j$ and $x_{ij}$ for $i\in I$ subject to
\begin{align}
 &\sum_j z_j\le1,\quad x_{ij}\le z_j,\quad
       \sum_{i\in I}x_{ij}=kz_j,                         \label{mass}\\
 &\sum_j b_{ij}x_{ij}\le1 &&(i\in I\cap E),             \label{e}\\
 &\sum_{j:\ b_{ij}\le t} x_{ij}\le t
     &&(i\in I\cap P,\ t\in\{b_{ij}:j\}).              \label{p}
\end{align}

\begin{theorem}\label{program}
The value of \eqref{risk} is the maximum of $\sum_j f_j z_j$
under \eqref{mass}--\eqref{p}. It is attained by a law supported on
at most $1+(m+1)|\mathcal A|M^2$ points. For a single rule the full
law of $(R,V)$ is characterized by adding the feasible $k=0$ cells,
including $(0,0)$, and requiring total mass one.
\end{theorem}

\begin{proof}
For each outcome choose a maximizing rule, breaking ties in a fixed
order. On outcomes with $k>0$ record the mass of cell $j$ as $z_j$
and the mass of that cell on which $i$ is rejected as $x_{ij}$.
Then \eqref{mass} holds. On a rejection the e-value spends at least
$b_{ij}$ and the p-value is at most $b_{ij}$, which gives \eqref{e}
and \eqref{p}. For the full law keep also $k=0$.

Conversely, sample $j$ with mass $z_j$. Assign residual mass to the
all-neutral outcome, meaning p-values one and e-values zero. Given
$j$ of positive mass, select a $k$-subset of $I$ with inclusion
probabilities $x_{ij}/z_j$. An explicit construction concatenates
intervals of these lengths in $[0,k)$ and selects those hit by
$U,U+1,\ldots,U+k-1$, for $U$ uniform on $[0,1)$. Each interval
has length at most one. The subset changes only at fractional parts
of endpoints, so at most $m+1$ subsets suffice.

Add any $r-k$ nonnulls. Set the selected coordinates at the
thresholds for $j$ and all others neutral. The nominated rule now
rejects precisely the chosen set, since neutral coordinates cannot pass
at any rank. The true e-means are bounded by \eqref{e}. For p-values
it suffices to check the possible nonneutral atoms, as in \eqref{p}.
The loss of the best rule is at least that of the nominated rule.
This proves the reverse inequality and the asserted support bound.
For a single rule the construction realizes every specified count law,
with zero-rank cells interpreted as all neutral.
\end{proof}

The variables correspond to cells and single-coordinate inclusions,
so the size is polynomial even if a cell admits exponentially many
rejected sets. Another way to use the result is to exhibit prices.
Give each e-row a nonnegative price $y_i$ and each p-row at $t$ a
nonnegative price $y_{it}$. In cell $j$ set
\[
 c_{ij}=b_{ij}y_i\quad(i\in E),\qquad
 c_{ij}=\sum_{t\ge b_{ij}} y_{it}\quad(i\in P).
\]

\begin{corollary}\label{dual}
Let $D_j$ be the sum of the $k$ smallest prices $c_{ij}$ among
true nulls. The risk is the minimum over these prices of
\[
 \sum_{i\in I\cap E}y_i+
 \sum_{i\in I\cap P}\sum_t t y_{it}
 +\max\{0,\max_j(f_j-D_j)\},
\]
where an empty set of cells contributes zero in the last term.
\end{corollary}
\begin{proof}
Expand each cell into columns for $k$-subsets as in the construction.
In the ordinary linear programming dual a single total-mass price must
cover each loss minus the cost of its subset. Its least possible value
is the last term.
\end{proof}

\section{Simultaneous calibration}

Suppose the losses are indicators. Retain only bad cells with $f_j=1$.
Let $C$ be the optimum for unit thresholds in the sense of scale one,
with $\sum z_j\le1$ deleted. This optimum is finite because each
remaining cell uses a positive amount of at least one bounded resource.

\begin{theorem}\label{scale}
Replace each p-threshold by $s b_{iar}$ and each e-threshold by
$b_{iar}/s$, where $s>0$ preserves the strict p-threshold cap.
The sharp probability of any bad outcome, maximized over laws, is
$\min(1,sC)$. The same formula gives the supremum probability of a
bad outcome at \emph{any} positive integer time for adapted evidence
whose true null components are valid at every bounded stopping time
in the joint filtration.
\end{theorem}

\begin{proof}
The order of thresholds is unchanged. Every right side in the resource
constraints scales by $s$ after moving the e-factor to the right.
A maximizing solution can be scaled down to total mass one if needed.
For monitoring through time $T$, stop at the first bad outcome or at
$T$. This is a stopping time for the fixed null set, even if that set
is unknown to the analyst. Apply the single-time bound and pass to
the limit. Holding the least favourable vector constant from time one
attains equality.
\end{proof}

For example, take two true nulls and one rule with p-thresholds
$(1/10,2/5)$ and e-thresholds $(10,5/2)$. Write $x,y,z$ for the
probabilities of rejecting the p-null only, the e-null only and both.
Then
\[
 x\le1/10,\quad x+z\le2/5,\quad 10y+(5/2)z\le1 .
\]
The sharp probability of any rejection is $17/40$, attained at
$(1/10,1/40,3/10)$. Indeed $x+y+z\le1/10+x+3z/4\le17/40$.
To target probability $1/20$ one can use $s=2/17$.

\begin{proposition}\label{unknown}
Within each type suppose coordinates can be ordered from easier to
harder, meaning that for every rule and rank the p-thresholds decrease
in this order and the e-thresholds increase. For fixed true null counts
of each type, the maximum risk occurs when the easiest coordinates
of each type are true. Thus $(|P|+1)(|E|+1)$ programs suffice for
unknown counts.
\end{proposition}
\begin{proof}
In the attaining construction transfer each true null to a distinct
easier coordinate of the same type. Use the new thresholds in every
cell. Each charged e-value decreases and each charged p-value increases.
The transferred variables remain valid and the designated count law
is unchanged after filling with nonnulls. Maximize over counts.
\end{proof}

\section{Simultaneous risk for local evidence streams}

An individual testing stream may be valid in its own filtration while others reveal its future. Wang, Dandapanthula and Ramdas \cite{WDR} explain the filtration issue for stopped e-BH and conditions restoring joint validity. We compute the worst cost of monitoring when the streams have only individual guarantees.

Suppose each true p-process satisfies $\Prob(\exists t:P_i(t)\le u)\le u$ and each true e-process satisfies $\Prob(\exists t:E_i(t)\ge u)\le 1/u$ at the thresholds of interest. Time runs over positive integers. These bounds hold under marginal validity at bounded stopping times in the respective local filtrations, by stopping at the first crossing up to a deterministic horizon. Dependence across streams is arbitrary. In \eqref{risk} take the maximum over times as well as rules, using the evidence at the \emph{same} time in every coordinate.

\begin{theorem}\label{localrisk}
Keep \eqref{mass} and \eqref{p}, replacing \eqref{e} by
\[
 \sum_{j:b_{ij}\ge u}x_{ij}\le1/u\qquad
       (i\in I\cap E,\ u\in\{b_{ij}:j\}).
\]
The modified optimum $V$ is the supremum of the monitored risk. It is unchanged if each true e-process must be a nonnegative supermartingale starting at one in its own filtration and each true p-process constant after time zero. If $d$ bounds the number of distinct critical e-values greater than one in any one coordinate, the supremum through time $H>d+1$ is at least $(1-(d+1)/H)V$.
\end{theorem}

\begin{proof}
The upper bound follows by recording a maximizing cell and a time attaining it. The loss has finite range. Every charged coordinate has crossed the corresponding threshold. For the lower bound draw the cell and the selected set as in Theorem~\ref{program}. For p-values and nonnulls use the same constant assignments. For each true e-coordinate record a request $R_i$, equal to its nominated threshold if selected, zero otherwise.

Here is a process construction for one coordinate. Denote its distinct critical values above one by $u_1<\cdots<u_l$, and set $u_0=1$. A ladder starts at one and at its $j$th step, when alive at $u_{j-1}$, jumps to $u_j$ with probability $u_{j-1}/u_j$, otherwise to zero. It drops to zero after the last level and stays there. This is a nonnegative supermartingale. Its highest level $U$ has $\Prob(U\ge u_j)=1/u_j$. The modified constraints give stochastic domination of $R_i$ by $U$. Thus by matching quantiles, with independent tie randomization on each atom of $R_i$, draw a ladder path whose maximum is at least $R_i$ and whose marginal law is the stated one. The maximum determines the entire ladder.

It remains to arrange that all requested levels are present simultaneously and all unselected nulls are then zero. Pick a common time $T$ uniformly in $\{1,\ldots,H\}$ independently of the entire construction. In coordinate $i$ set $J_i=j$ if $R_i=u_j>1$, $J_i=0$ if $0<R_i\le1$, and $J_i=d+1$ if $R_i=0$. Let the time of the initial one of the ladder be
\[
 S_i=(T-J_i)\bmod H\ \in\{0,\ldots,H-1\}.
\]
Keep the process at one until $S_i$, then run the ladder. Conditional on all paths and requests $S_i$ is uniform. Hence in the filtration revealing this start time and the successive ladder observations the process is a supermartingale, and so also in its natural filtration. On $T>d+1$ no wrap occurs. Every selected null passes at time $T$, and every unselected e-null has already returned to zero. Neutral coordinates never pass, so the nominated rejection count and loss are realized. This proves the finite bound. Let $H$ grow.
\end{proof}

\begin{corollary}\label{harmonic}
For e-BH at $0<\alpha<1$ and $M$ true nulls among $M$ tests, the sharp probability of any rejection at any time under local validity is $\min(1,\alpha\sum_{r=1}^M1/r)$.
\end{corollary}
\begin{proof}
The threshold at rank $r$ is $M/(\alpha r)$. Averaging over permutations, cells of probability $z_r$ give each null inclusion mass $rz_r/M$. Thus $\sum_{r\le j}r z_r\le\alpha j$. Summation by parts bounds $\sum z_r$ by the stated harmonic sum. Take $z_r=\alpha/r$ scaled down proportionally if needed.
\end{proof}

For instance with two e-null thresholds $10,5/2$, the sharp one-time probability is $2/5$, by the mean budget. The local monitored value is $1/2$, using masses $1/10$ for each single rejection and $3/10$ for both. The construction above allows the analyst to inspect all times without needing to observe which coordinates are null when applying the testing rule.

\section*{How many paths must be independent?}

Corollary~\ref{harmonic} permits unrestricted coupling of the
ladders in Theorem~\ref{localrisk}.  Suppose instead that any
subfamily of at most $k$ entire paths is independent.  Under the
global null let $R_k(\alpha)$ be the supremum, over $M\ge k$ and
all such local nonnegative supermartingales starting at one, of the
probability that e-BH ever rejects.  The reciprocal path maxima
suggest a Simes problem.  Independence up to order $k$ fixes the
first $k$ factorial moments of counts from identical ladders, but
a single law must distribute those moments across all ranks.

\begin{slateconjecture}
For every fixed integer $k\ge2$, as $\alpha\downarrow0$,
\[
 R_k(\alpha)=\alpha+
 \left(1-\frac1k\right)^{k-1}\alpha^k\log(1/\alpha)
 +O_k(\alpha^k).
\]
\end{slateconjecture}

A candidate for the logarithmic term is to spread rare crossings
over ranks $r$ with mass proportional to $1/r$.  Within such a
crossing, the proposed profile for the $r$ reciprocal maxima in
$[0,\alpha r/M]$, rescaled to $[0,1]$, has density proportional to
$x^{1/(k-1)}$.  Compatibility of these profiles across ranks is the
central constraint.

\begin{slatequestion}
Replace independence by requiring every path to be a supermartingale
in the joint natural filtration of every subfamily of at most $k$
paths containing it.  Under the global null, what is the sharp
inflation $\sup_{0<\alpha<1}\sup_{\rm laws}
\Prob(\text{e-BH ever rejects})/\alpha$ up to bounded additive
error as $M/k\to\infty$, uniformly for $2\le k\le M/2$?
\end{slatequestion}

\begin{slatequestion}
Retain $k$-wise independence of the true null paths only and
allow $L\ge1$ arbitrary nonnull paths.  At a fixed fraction
$L/M\to\lambda\in(0,1)$ and fixed $0<\alpha<1$, what is the
limiting worst expected supremum over time of the false discovery
proportion of e-BH?  How does it depend on $k$ when the nonnull
paths may depend on all the null trajectories?
\end{slatequestion}

\end{document}